\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{enumitem,fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=teal!65!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={David Ganz},pdftitle={Degrees of Domination Between Locally Birational Varieties},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\ind}{ind}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\NN}{\mathbb N}
\newcommand{\GG}{\mathbb G}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cl}[1]{[#1]}
\newcommand{\bir}{\sim_{\mathrm{bir}}}
\newcommand{\st}{\succeq_{\mathrm{st}}}
\newcommand{\bits}{\mathcal P}
\newcommand{\dom}{\dashrightarrow}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\sk}{\mathcal R}
\setlist{itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[2]
\title{\vspace{-1.7em}Degrees of Domination Between\\Locally Birational Varieties}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle\vspace{-1.2em}
\begin{abstract}
Over any number field $k$ and for each $m\geq 1$ we construct smooth projective varieties $H_S$ of dimension $6m$ indexed by sets of at most $m$ positive integers. They have rational points, are geometrically isomorphic and are birational over every completion of $k$. For distinct $S,T$, a dominant rational map from $H_S$ to $H_T$ of degree $d$ exists over some extension of degree $n$ if and only if
\[
  2^{|T\setminus S|}\mid n
  \qquad\text{and}\qquad
  2^{|S\triangle T|}\mid nd .
\]
The first divisibility persists under arbitrary projective stabilization of the source. For a finite list of directed comparisons the least common extension degree is $2^{|D|}$, where $D$ is the union of the sets $T\setminus S$. We classify and count all fields attaining that minimum.

The construction uses quadric fibrations over a quintic surface. Over every field extension, stable domination is exactly multiset containment for two-dimensional subspaces of the square-class group. An index formula for products of the generic quadrics controls the degree of a map.
\end{abstract}
\tableofcontents
\vfill
\begin{center}
\small
\textbf{Two distinct singleton labels over a number field}\\[4pt]
\begin{tabular}{lcc}
\toprule
Comparison & Least extension degree & Minimal fields\\
\midrule
Dominant map in one direction & $2$ & $3$\\
Birationality & $4$ & $15$\\
\bottomrule
\end{tabular}\\[4pt]
See Theorem~\ref{thm:joint} and Example~\ref{ex:quartic}. Every completion admits a birational map.
\end{center}
\newpage
\section{Introduction}\label{sec:intro}

Suppose that two smooth projective varieties over a number field are birational at every place. How large a field extension is required to make one dominate the other? If one allows maps of higher degree, how far can one reduce the degree of that extension?

For $m=1$ consider two members $H_{\{1\}}$ and $H_{\{2\}}$ of the family below. They are sixfolds with rational points. Over every completion they are birational to the same product of a surface with projective space. Over the ground field neither dominates the other, even after multiplying the source by any projective space. Over some quadratic extension a degree-two map exists. A birational map first appears in degree four. There are exactly fifteen such quartic fields in a fixed algebraic closure.

\subsection{Statements}

All varieties are geometrically integral unless otherwise specified. We write $S\sd T$ for the symmetric difference of sets. A dominant rational map $X\dom Y$ of equal-dimensional varieties has degree $[k(X):k(Y)]$ for the induced field inclusion. We write $X\succeq Y$ if a dominant rational map exists and $X\st Y$ if
$X\times\PP^r\succeq Y$ for some $r\geq0$. We call the latter relation \emph{stable domination}. Stable birationality means birationality after multiplying both sides by projective spaces, possibly of different dimensions. Put
\[
 I_m=\{S\subseteq\NN_{>0}: |S|\leq m\}.
\]
All extensions of specified degree are finite. No normality hypothesis is imposed.

\begin{theorem}[Field degree and map degree]\label{thm:main}
For every number field $k$ and $m\geq1$ there are smooth projective $k$-varieties $H_S$, $S\in I_m$, of dimension $6m$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item They have $k$-points and occur as fibers of one smooth projective family over $(\GG_m)^{2m}$ trivialized by squaring the parameters. Over every completion of $k$ they are birational to $B^m\times\PP^{4m}$ for the same smooth quintic surface $B$.
\item There exists an extension $F/k$ of degree $n$ with $(H_S)_F\st(H_T)_F$ if and only if $2^{|T\setminus S|}\mid n$. The same criterion holds for ordinary domination. In particular over $k$ the order is reverse inclusion.
\item For $S\ne T$ and positive integers $n,d$, a dominant rational map
$(H_S)_F\dom(H_T)_F$ of degree $d$ exists over some extension $F/k$ of degree $n$ if and only if
\begin{equation}\label{eq:degree}
  2^{|T\setminus S|}\mid n,\qquad
  2^{|S\sd T|}\mid nd .
\end{equation}
After multiplying both varieties by $\PP^1$ the criterion holds for all $S,T$. The necessity holds after any equal projective stabilizations.
\end{enumerate}
\end{theorem}

For $d=1$ this gives the least field degree for birationality. For $n=1$ and $S\supseteq T$ the least degree of a map is $2^{|S\setminus T|}$. Thus even in the direction where a map is defined over $k$, the cost of forgetting labels can be large.

\begin{theorem}[Simultaneous comparisons]\label{thm:joint}
For a finite list $\mathcal L$ of pairs $(S,T)$ in $I_m\times I_m$, put
\[
 D=\bigcup_{(S,T)\in\mathcal L}(T\setminus S).
\]
The degrees of finite extensions over which every requested stable domination $H_S\st H_T$ holds are precisely the positive multiples of $2^{|D|}$. The same statement holds for ordinary domination. Every extension attaining the minimum is multiquadratic. In a fixed algebraic closure their number is
\begin{equation}\label{eq:count}
 \sum_{\mathcal M}6^{|\mathcal M|}\,3^{|D|-2|\mathcal M|},
\end{equation}
where $\mathcal M$ runs over matchings on $D$, including the empty matching, subject to
\[
   |P\cap T|\leq |P\cap S|
   \quad\text{for every edge }P\in\mathcal M
   \text{ and every }(S,T)\in\mathcal L .
\]
\end{theorem}

For a single comparison all edges are forbidden, so there are exactly $3^{|T\setminus S|}$ minimal fields. For comparisons in both directions, the admissible edges join $S\setminus T$ to $T\setminus S$. Mutual stable domination, stable birationality and birationality agree in this family over every extension. The six choices for a matched pair come from the automorphisms of a two-dimensional vector space over $\FF_2$.

\subsection{What forces the degree}

The surface $B$ has an embedding by its canonical system and no regular one-forms. The wedge product on global two-forms makes each factor of $B^m$ visible to dominant maps. On top of each factor we put a four-dimensional quadric with coefficients in three binary blocks. The three square classes of these blocks are the three nonzero elements of a plane in $k^\times/k^{\times2}$. The quadric acquires a point over the function field of the base exactly when this plane drops dimension. A permutation of the three blocks is realized by an automorphism of the base. These properties give a classification over arbitrary field extensions in Theorem~\ref{thm:class}.

Once the field extension is fixed, a dominant map must match every surviving target plane with an identical source plane. That requirement gives the first divisibility and the simultaneous theorem. The second divisibility uses an additional observation. After making the target rational over its base, the generic point of the source yields a point of a product of quadrics over a field of degree equal to the map degree. One can bound the index of this product using separate pairs of valuation parameters on the different surface factors. The bound survives ramification because every pair that loses independence modulo two in the value group costs a factor of two in the ramification index.

\subsection{Relation to earlier work}

Mazur's question on companions~\cite[\S5]{Mazur} uses isomorphism over every completion. The sixfolds in~\cite{Companions} share a dense open and hence are birational over the ground field. The present family uses local birationality. Its members can be incomparable for stable domination globally. We make no assertion of local isomorphism for the projective models. The local square conditions are examples of the phenomenon of polynomials having roots over all local fields but no root over the ground field, studied by Sonn~\cite{Sonn}. For related questions about local and global linear spaces on projective varieties see Jahnel and Loughran~\cite{JL}.

We use twists by a finite group in the sense of~\cite{DR}. In the geometry of quadric bundles, hyperbolic equivalence gives a sufficient condition for relative birationality in equal dimension~\cite{Kuz}. Hassett, Pirutka and Tschinkel~\cite{HPT} study variation of stable rationality in families of complex quadric surface bundles. In our construction the varieties become isomorphic over the algebraic closure, and the base of a dominant map is recovered from the absolute variety. The relationship between rational maps, degrees of closed points and dimension for anisotropic quadrics plays a central role in Karpenko and Merkurjev~\cite{KM}. Rost's degree formula relates map degrees and indices through characteristic numbers, as discussed by Haution~\cite{Haution}. Each total space here has index one because of its rational point. Our degree calculation concerns products of a specific class of quadrics over a function field and uses an explicit valuation.

Barez~\cite[\S\S4--5]{Barez} constructs intersections of quadrics over an abelian base using coefficients of different valuations modulo two. Section~\ref{sec:transfer} adapts this construction to arbitrary projective point tests over a fixed type of canonically embedded base. The proofs of Theorems~\ref{thm:main} and~\ref{thm:joint} use only the three-block quadric and do not depend on that extension of the method or on any undecidability result.

\section{One sixfold and its twists}\label{sec:single}

Throughout Sections~\ref{sec:single} and~\ref{sec:class}, $K$ is any field of characteristic zero. Vector spaces of square classes are written additively. Thus $\cl{a}+\cl{b}=\cl{ab}$ in $A_K=K^\times/K^{\times2}$.

\subsection{The surface and the quadric}

Take
\[
 B=\{x^5+y^5+z^5=w^5\}\subset\PP^3,\qquad u=x/z,\quad v=y/z.
\]
The partial derivatives show that $B$ is smooth. It is geometrically integral since distinct hypersurface components in $\PP^3$ would meet. The point $o=[0:0:1:1]$ has regular parameters $u,v$. The point $p=[1:-1:1:1]$ lies in the open set $U$ where $xyz\ne0$.

\begin{lemma}\label{lem:base}
The canonical bundle of $B$ is $\mathcal O_B(1)$, with basis of sections $x,y,z,w$ in this identification. Moreover $H^0(B,\Omega_B^1)=0$.
\end{lemma}
\begin{proof}
The conormal sequence has first term $\mathcal O_B(-5)$ and middle term $\Omega^1_{\PP^3}|_B$. Taking determinants and using the Euler sequence gives the canonical bundle. The restriction sequence for $\mathcal O(1)$ gives the basis. The middle term of the conormal sequence embeds into $\mathcal O_B(-1)^{\oplus 4}$, so has no sections. The restriction sequence
\[
 0\to\mathcal O_{\PP^3}(-10)\to\mathcal O_{\PP^3}(-5)\to
 \mathcal O_B(-5)\to0
\]
gives $H^1(B,\mathcal O_B(-5))=0$ by vanishing of intermediate cohomology of line bundles on $\PP^3$. This proves the claim. We use the standard computations in~\cite[Tags 01XS and 0FMG]{Stacks}.
\end{proof}

For $a,b\in K^\times$, set $q_c(X)=X_0^2-cX_1^2$. Let $Q(a,b)$ denote the smooth projective quadric over $K(B)$ given by
\begin{equation}\label{eq:q}
 u q_a(X)+v q_b(Y)+q_{ab}(Z)=0,\qquad [X:Y:Z]\in\PP^5 .
\end{equation}
Over $U$ we use the identical equation as a family. The homogeneous coefficients before division by $z$ are $x,y,z$. This symmetry will matter.

\begin{lemma}[Point test]\label{lem:point}
The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Q(a,b)$ has a $K(B)$-point.
\item At least one of $a,b,ab$ is a square in $K$.
\item $Q(a,b)$ is $K(B)$-rational.
\end{enumerate}
\end{lemma}
\begin{proof}
A square gives a point on one binary block. Projection from a point on a smooth quadric gives rationality, since a general line through that point has a unique second intersection. Rationality gives a point over an infinite field.

For the remaining direction, use the completion $K[[u,v]]$ at $o$ to embed $K(B)$ in $K((v))((u))$. Take first the $u$-order and then the $v$-order of the leading coefficient. This gives a valuation $\nu$ with lexicographically ordered values in $\ZZ^2$ and residue field $K$. If $c$ is a nonsquare in $K$, then for any nonzero binary vector $W$,
\[
 \nu(q_c(W))=2\min_i\nu(W_i).
\]
Indeed, after dividing $W$ by a coordinate of least value the residue vector is nonzero and its binary form is anisotropic. We use $\nu(0)=+\infty$. If all three constants are nonsquares, the nonzero terms of~\eqref{eq:q} have pairwise distinct values modulo $2\ZZ^2$. A unique term of smallest value cannot cancel.
\end{proof}

The proof is an iterated residue-form argument of the kind used for Springer's theorem~\cite{Springer} on quadratic forms over complete discretely valued fields, also treated in~\cite[Chapter VI]{Lam}. It works without any assumptions on the square-class rank of $K$.

\subsection{A common smooth model}

\begin{proposition}\label{prop:model}
There is a smooth projective family over $\GG_m^2$ over $\QQ$ with fibers $Y(a,b)$ equipped with morphisms to $B$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the restriction over $U$ is the family in~\eqref{eq:q},
\item the family over the parameter torus becomes constant after the cover $(s,t)\mapsto(s^2,t^2)$, and
\item all the fibers are geometrically integral sixfolds with a rational point over their field of definition.
\end{enumerate}
\end{proposition}
\begin{proof}
Start with the quadric family over $U$ for $(a,b)=(1,1)$. It is smooth with geometrically integral fibers. Its total space is geometrically integral, since it is smooth over a geometrically integral base and its geometric generic fiber is integral. Take its reduced closure in $B\times\PP^5$. The group $G=\mu_2^2$ acts on $(X_1,Y_1,Z_1)$ by the signs $(\epsilon,\eta,\epsilon\eta)$, fixing all other coordinates. The action preserves the closure. Use a projective resolution by blowups which is functorial for isomorphisms and is unchanged over the smooth locus~\cite{BMT}. It gives a smooth projective sixfold $Y$ with a $G$-action over $B$.

On the double square-root cover of the parameter torus take $Y$ times the cover, with the diagonal $G$-action. This is a descent datum for the finite \'etale $G$-torsor. Descent is effective for this projective scheme~\cite[Tag 0CCH]{Stacks}. For projectivity take the tensor product of all translates of an ample line bundle on $Y$. Permuting the tensor factors linearizes it. The descended bundle is relatively ample by faithfully flat descent~\cite[Tag 0D2P]{Stacks}, and the morphism is proper by descent. The family is smooth by the same \'etale-local test. The map to $B$ descends.

The substitution $(X_1,Y_1,Z_1)\mapsto(sX_1,tY_1,stZ_1)$ identifies the pullback of~\eqref{eq:q} with the constant model over $U$ and realizes its descent datum. Finally at $p$ the vectors $X=Y=(1,0)$, $Z=(0,0)$ give a point on all fibers. Geometric integrality and the dimension can be checked after the cover.
\end{proof}

We call the pair $(a,b)$ \emph{active over $K$} if
\[
 P_K(a,b)=\langle\cl a,\cl b\rangle\subset A_K
\]
has dimension two. An inactive pair gives $Y(a,b)\bir B\times\PP^4$ over $B$, by Lemma~\ref{lem:point}. We do not require its quadratic form to be hyperbolic.

\begin{lemma}\label{lem:same}
Two active pairs with the same plane give birational sixfolds over $K$.
\end{lemma}
\begin{proof}
The three nonzero classes of each plane are listed by $a,b,ab$. Match the two triples by a permutation. The corresponding permutation of $x,y,z$ is an automorphism of $B$. After that permutation, rescale the second entry of each binary block by the square root of the corresponding coefficient ratio in $K$. This identifies the families over $U$.
\end{proof}

\section{Domination over an arbitrary extension}\label{sec:class}

For a list $\mathbf a=((a_i,b_i))_{1\le i\le m}$ define
\[
 X(\mathbf a)=\prod_{i=1}^m Y(a_i,b_i),\qquad
 \bits_K(\mathbf a)=\big\{\!\big\{P_K(a_i,b_i):\dim P_K(a_i,b_i)=2\big\}\!\big\}.
\]
The braces denote a multiset. In particular, equal active planes are counted with multiplicity. Write $\pi_{\mathbf a}:X(\mathbf a)\to B^m$ for the product map. We use the same notation after adjoining projective factors to the source.

\begin{lemma}[Recovery of the base]\label{lem:recover}
Every dominant rational map
\[
 g:X(\mathbf a)\times\PP^r\dom B^m
\]
has the form $\sigma\circ\pi_{\mathbf a}$ for an automorphism $\sigma$ of $B^m$ over $K$ given by a permutation of the factors followed by automorphisms on the individual factors. The same conclusion holds with source $B^m\times\PP^r$ and its first projection.
\end{lemma}
\begin{proof}
Over an algebraic closure the source is birational over $B^m$ to $B^m\times\PP^N$ for some $N$. Work with this model. For each component $g_j$ pull back regular two-forms from $B$. A rational map from a smooth variety to a proper variety is defined in codimension one by the valuative criterion. Hence the pullbacks extend to global two-forms since a locally free sheaf on a smooth variety has the extension property across codimension at least two. In a local trivialization this is the assertion that a Noetherian normal domain is the intersection of its localizations at height-one primes inside its fraction field. Dominance and characteristic zero give injectivity on two-forms by the inclusion of differentials of function fields. Indeed any transcendence basis of the target function field extends to one of the source function field, and both are separating in characteristic zero.

By Lemma~\ref{lem:base}, the product formula for differentials and the vanishing of positive-degree regular forms on $\PP^N$, the space of regular two-forms on the source is
\[
 \bigoplus_{i=1}^m V_i,\qquad V_i=\operatorname{pr}_i^*H^0(B,K_B).
\]
For $\omega=\sum_i\omega_i$ in this space, its square is
$2\sum_{i<j}\omega_i\wedge\omega_j$. Each summand belongs to a different direct summand of the four-forms and identifies there with $\omega_i\otimes\omega_j$. Thus $\omega\wedge\omega=0$ forces at most one nonzero $\omega_i$.

Every form pulled back by $g_j$ squares to zero. The image is a vector subspace, so it lies in a single $V_i$, since the sum of nonzero forms in distinct factors would violate the square condition. Both spaces have dimension four. Taking ratios of a basis of the pulled-back two-forms identifies the canonically embedded $g_j$ with the $i$th projection followed by a projective linear transformation. Indeed the common differential factor cancels in each ratio. The transformation preserves $B$ by dominance. No two output factors can use the same input factor, again by dominance. This gives the asserted form over the algebraic closure.

The resulting automorphism of $B^m$ is unique because the original base projection is dominant. It is therefore Galois invariant and descends to $K$, as do the indicated maps of the individual factors.
\end{proof}

\begin{theorem}[Classification by square classes]\label{thm:class}
For lists $\mathbf a,\mathbf b$ of length $m$ over any field $K$ of characteristic zero, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X(\mathbf a)\st X(\mathbf b)$.
\item $X(\mathbf a)\succeq X(\mathbf b)$.
\item $\bits_K(\mathbf b)$ is a submultiset of $\bits_K(\mathbf a)$.
\end{enumerate}
Equality of the multisets, mutual stable domination, stable birationality and birationality are equivalent. The statements hold after every extension, with the planes recomputed in the new field.
\end{theorem}
\begin{proof}
Suppose (iii) holds. Match active target factors with active source factors having the same plane and use Lemma~\ref{lem:same}. Every remaining target is birational to $B\times\PP^4$. An inactive source maps to it birationally. For an active source, projection of the generic quadric from the point with $Z_0=1$ and all other coordinates zero has degree two onto $\PP^4$. This point is off the quadric. Taking products gives (ii), which implies (i).

Assume (i) and compose a witnessing map with the target projection to $B^m$. By Lemma~\ref{lem:recover}, a fixed active target factor $j$ uses a single input surface $i$ via an automorphism of $B$. Let $L$ be the function field over $K$ of the other source sixfolds and the auxiliary projective space. This is a regular extension, so $A_K\to A_L$ is injective. Over $L$ the map to the $j$th sixfold is a rational map from the $i$th one covering an automorphism of $B_L$.

If the $i$th pair is inactive, its generic fiber is rational. The target quadric, pulled back along that base automorphism, would acquire a point over a purely transcendental extension of $L(B)$. Specialize the free variables on the nonempty open domain of this point over the infinite field $L(B)$. Undoing the base automorphism then gives a point of the target quadric over $L(B)$, contradicting Lemma~\ref{lem:point}.

For each nonzero class $\alpha$ in the active source plane, extend $L$ by a square root of a representative of $\alpha$. The source becomes inactive. The same argument forces the target to become inactive. The kernel on square classes for this quadratic extension is the line generated by $\alpha$, as is seen by squaring $x+y\sqrt{\alpha}$ with $x,y\in L$ (using a representative in this expression). Thus the target plane contains every nonzero class of the source plane. The two planes agree over $L$ and hence over $K$. Distinct target factors use distinct source factors. This proves (iii).

Equality of multisets allows birational matching of every factor. Stable birationality implies mutual stable domination by projection, which forces equality by (iii).
\end{proof}

\begin{corollary}\label{cor:odd}
For these products, domination and birationality descend through arbitrary odd-degree finite field extensions. Cancellation of a common product of the sixfolds holds for both relations.
\end{corollary}
\begin{proof}
An odd-degree extension kills no nonzero square class. Cancellation follows by subtracting the same multiplicities on both sides of a multiset comparison.
\end{proof}

\section{The arithmetic family and simultaneous comparisons}\label{sec:arithmetic}

\subsection{Independent planes with local dependence}

Fix a number field $k$. Choose distinct positive rational primes $p_1,p_2,\ldots$ unramified in $k$ with
\[
 p_j\equiv 1\pmod{8\prod_{i<j}p_i}.
\]
Dirichlet's theorem gives infinitely many choices at each step. In fact, for a given modulus $N>1$, a prime divisor of the cyclotomic value $\Phi_N(a)$ with $a$ a sufficiently large multiple of $N$ and of the excluded primes will do. That divisor divides neither $a$ nor $N$, since $\Phi_N(0)=1$. The reduction of $a$ has order $N$ by separability of $X^N-1$ in the residue field.

Set $a_i=p_{2i-1}$, $b_i=p_{2i}$ and $V_i=P_k(a_i,b_i)$. At a place over $p_j$, the normalized valuation of $p_j$ is one and the other primes are units. Thus the $V_i$ have dimension two and their sum in $A_k$ is direct. In contrast, at every completion of $k$ each pair is inactive. It suffices to check this over the completions of $\QQ$. Both primes are squares at infinity and at $2$. At an odd prime away from the pair, one of $a_i,b_i,a_ib_i$ is a square since the unit square-class group has order two. At either prime of the pair the other is a square by the congruences and quadratic reciprocity. We use the standard local square criteria in~\cite[Chapters I--II]{Serre}.

For each $S\in I_m$ set
\begin{equation}\label{eq:family}
 H_S=\prod_{i\in S}Y(a_i,b_i)\times Y(1,1)^{m-|S|}.
\end{equation}
Order the factors of $S$ increasingly, for definiteness. Products of Proposition~\ref{prop:model} give the family over the torus and the points required in Theorem~\ref{thm:main}(i). The local comparison follows by Lemma~\ref{lem:point}. Over $k$ the active planes are distinct, so Theorem~\ref{thm:class} gives exactly reverse inclusion. In particular the singletons give an infinite antichain already among sixfolds.

For example, over $\QQ$ the sequence may start with $17,137$. The corresponding quadric over $\QQ(B)$ has the three binary coefficients $17,137,2329$. Its fibration is birational over every $\QQ_v$ to $B\times\PP^4$, yet $B\times\PP^4$ cannot stably dominate it over $\QQ$. By the point test, the three quadratic fields obtained by adjoining the individual square roots each give a birational map.

\subsection{Kernels of square-class maps}

For a finite set $J$ of indices and $F/k$ finite write
\[
 V_J=\bigoplus_{i\in J}V_i,\qquad
 \sk_F=\ker\left(V_J\longrightarrow A_F\right).
\]
The choice of $J$ will be specified in each use. Write $\nu_2(n)$ for the exponent of $2$ in a positive integer $n$.

\begin{lemma}\label{lem:kummer}
For a finite-dimensional subspace $R\subseteq A_k$, the field $k(\sqrt R)$ obtained by adjoining square roots of representatives of a basis has degree $2^{\dim R}$. The kernel of $A_k\to A_{k(\sqrt R)}$ is exactly $R$. In particular
\[
 k(\sqrt{\sk_F})\subseteq F,\qquad \dim\sk_F\leq\nu_2([F:k]).
\]
\end{lemma}
\begin{proof}
Induct on the basis length. The kernel assertion for the preceding field shows that the next root gives a quadratic extension. The independent sign changes then act on the square-root monomial basis with distinct characters. Every square root of an element of $k^\times$ in that field is an eigenvector under all the sign changes, so it is a scalar multiple of one of these monomials. This gives the kernel assertion and completes the induction. The proof works over every field of characteristic zero.
\end{proof}

\subsection{All minimal fields}

Let $J$ be the union of every set occurring in $\mathcal L$. Group the indices in $J$ according to their behavior over $F$. An inactive index is kept as a singleton. Active indices are grouped by equality of their planes in $A_F$. Write $\mathcal C$ for the collection of active groups. By Theorem~\ref{thm:class} the comparisons hold over $F$ exactly when
\begin{equation}\label{eq:inequality}
 |C\cap T|\leq |C\cap S|
 \quad(C\in\mathcal C,\ (S,T)\in\mathcal L).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
For each inactive index $i$, the kernel inside $V_i$ has dimension at least one. For an active group $C$ of size $h$, the image of $V_C$ has dimension exactly two, so its kernel has dimension $2h-2$. These kernels have disjoint support. If $h=1$, condition~\eqref{eq:inequality} forces $C\cap D=\varnothing$. If $h\geq2$, then $2h-2\geq h$. Consequently
\begin{align}
 \nu_2([F:k])\ \geq\ \dim\sk_F
 &\ \geq\ \#\{\text{inactive indices}\}
     +\sum_{C\in\mathcal C}(2|C|-2)\notag\\
 &\ \geq\ |D| .\label{eq:budget}
\end{align}
Adjoining $\sqrt{a_i}$ for every $i\in D$ has degree $2^{|D|}$ by Lemma~\ref{lem:kummer} and makes all the comparisons hold. An extension of any further positive degree exists by Eisenstein's criterion at a finite place. All the maps persist under base change, since their sources and targets are geometrically integral.

Suppose now $[F:k]=2^{|D|}$. Equality holds throughout~\eqref{eq:budget}. An inactive index belongs to $D$ and its kernel is a line. Every nonsingleton active group is a pair contained in $D$. All indices outside $D$ are active singletons. The full kernel is the direct sum of the kernels just counted. For an active pair $\{i,j\}$ the maps from $V_i$ and $V_j$ to the common image are isomorphisms. The kernel inside $V_i\oplus V_j$ is the graph of their induced isomorphism $V_i\to V_j$. By Lemma~\ref{lem:kummer}, $F=k(\sqrt{\sk_F})$.

Conversely choose any matching satisfying~\eqref{eq:inequality} on its edges, any line in each unmatched $V_i$ for $i\in D$, and the graph of any isomorphism for each matched pair. Take the direct sum $R$ of these subspaces. Its dimension is $|D|$. Over $k(\sqrt R)$ the kernel is exactly $R$. There are no additional equalities of active planes because distinct groups occupy distinct summands in $V_J/R$. Thus the nonsingleton active groups are exactly the chosen edges. The other active indices lie outside $D$ and satisfy~\eqref{eq:inequality}. All comparisons follow.

Each unmatched index has three line choices and each edge has $|\mathrm{GL}_2(\FF_2)|=6$ graph choices. The kernel recovers the partition and all the choices, hence distinct choices give distinct fields. This proves~\eqref{eq:count}.
\end{proof}

In particular this proves Theorem~\ref{thm:main}(ii). More generally, for any successful $F$ with $\nu_2([F:k])=|D|$, the proof shows that $F$ contains one of the minimal fields and has odd degree over it.

\begin{corollary}[Birational comparison]\label{cor:bir}
Put $a=|T\setminus S|$ and $b=|S\setminus T|$. The minimum field degree for birationality, stable birationality or mutual stable domination is $2^{a+b}$. The number of minimal fields for any of these tests is
\[
 \sum_{j=0}^{\min(a,b)}
 \binom{a}{j}\binom{b}{j}j!\,6^j3^{a+b-2j}.
\]
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:class} and~\ref{thm:joint} to both directions. Each edge has one endpoint on each side of the symmetric difference. Count the matchings of size $j$ by choosing their endpoints and a bijection.
\end{proof}

\begin{example}\label{ex:quartic}
Take distinct singleton labels $i,j$. Nine minimal quartic fields kill a line of each plane. Six identify the planes while leaving both active. For instance
\[
 k(\sqrt{a_i a_j},\sqrt{b_i b_j})
\]
identifies the displayed bases. Over this field the two varieties are birational although neither is stably dominated by $H_\varnothing$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 every node/.style={font=\small},
 pt/.style={circle,fill=teal!75!black,inner sep=2.5pt}]
 \foreach \x/\l in {0/{V_i},2.6/{V_j},7/{V_i},9.6/{V_j}}{
 \node at (\x,1.05) {$\l$};
 \foreach \y in {0,.38,.76}{\node[pt] at (\x,\y) {};}
 }
 \draw[thick,->] (0,.38)--(.88,.38) node[right] {$0$};
 \draw[thick,->] (2.6,.76)--(3.48,.76) node[right] {$0$};
 \draw[thick] (7,.76)--(9.6,.38);
 \draw[thick] (7,.38)--(9.6,0);
 \draw[thick] (7,0)--(9.6,.76);
 \node at (1.8,-.45) {Two lines killed};
 \node at (8.3,-.45) {One identification};
\end{tikzpicture}
\caption{Each column shows the three nonzero square classes of one plane. The two kinds of quartic fields in Example~\ref{ex:quartic} contribute $3^2$ and $3!$ possibilities respectively.}
\label{fig:fields}
\end{figure}

\begin{corollary}[A finite order]\label{cor:poset}
Every nonempty finite partially ordered set of size $m$ occurs as the domination order of a subfamily of~\eqref{eq:family} over $k$. The subfamily is pairwise birational at all completions. No finite extension of $k$ makes the entire family~\eqref{eq:family} pairwise stably birational.
\end{corollary}
\begin{proof}
Label an element $x$ by the principal upper set $\{y:y\geq x\}$ after numbering the elements. Then $x\leq y$ if and only if the label of $x$ contains the label of $y$, exactly the condition for a map from the former to the latter. For the last assertion take arbitrarily many comparisons from the empty set to distinct singletons and use Theorem~\ref{thm:joint}.
\end{proof}

\section{The index of a product of generic quadrics}\label{sec:index}

Let $K$ again have characteristic zero. For a list $\mathbf a=((a_i,b_i))_{i=1}^m$ over $K$, take
\[
 c_K(\mathbf a)=
 \min_{\gamma_i\in\{a_i,b_i,a_ib_i\}}
 \dim_{\FF_2}\langle \cl{\gamma_1},\ldots,\cl{\gamma_m}\rangle
 \quad\text{in }A_K.
\]
An inactive index can be ignored, since a representative of the zero class may be chosen. Different active planes need not form a direct sum in this definition. We write $u_i,v_i$ for the parameters on the $i$th factor of $B^m$.

For a proper variety $Z$ over a field $M$, its index $\ind Z$ is the greatest common divisor of the degrees of closed points. Equivalently it is the greatest common divisor of the degrees of finite extensions over which $Z$ acquires a point, by taking images of points. We compute this invariant on the generic fiber of $\pi_{\mathbf a}$, not on the total space, which has a rational point.

\begin{theorem}[Exact generic index]\label{thm:index}
Over $M=K(B^m)(t_1,\ldots,t_s)$ for any $s\geq0$, let $Z$ be the product of the quadrics~\eqref{eq:q} for $\mathbf a$, the $i$th using $u_i,v_i$. Then
\[
 \ind Z=2^{c_K(\mathbf a)}.
\]
This index is attained by a constant field extension making $Z$ rational.
\end{theorem}
\begin{proof}
Choose representatives attaining the minimum and adjoin their square roots to $K$. By Lemma~\ref{lem:kummer} this gives degree $2^{c_K(\mathbf a)}$, unchanged over $M$ by geometric integrality of $B^m$. Every factor is then rational with a point. We prove the divisibility in the opposite direction.

Put $K'=K(t_1,\ldots,t_s)$. The regular parameters at $o^m$ give an embedding of $M$ into
\[
 \widehat M=K'((v_m))((u_m))\cdots((v_1))((u_1)).
\]
Indeed the completed local ring at $o^m$ over $K^{\prime}$ is the power series ring in these parameters, which embeds into the displayed iterated Laurent series field. The composite valuation takes first the order in $u_1$, then in $v_1$, and so on. Its group is $\Gamma=\ZZ^{2m}$ in lexicographic order, with the values of $u_i,v_i$ the corresponding basis vectors.

Suppose $Z(L)\ne\varnothing$ for a finite extension $L/M$. The algebra $L\otimes_M\widehat M$ is a product of fields since $L/M$ is separable. The degrees of these factors over $\widehat M$ sum to $[L:M]$. Fix one factor $N$. Extend the outer valuation to $N$ and continue successively on the residue fields. Write $\Gamma_N$ for the resulting composite value group, $E$ for the last residue field and
\[
 e=[\Gamma_N:\Gamma],\qquad f=[E:K'].
\]
Then
\begin{equation}\label{eq:ef}
 [N:\widehat M]=ef.
\end{equation}
At each step the current ground field is complete discretely valued and the finite extension is separable, so the degree equals the ramification index times the residue degree~\cite[Tag 0EXQ, Remark 15.113.6]{Stacks}. Multiplying these identities gives~\eqref{eq:ef}. Indeed the index of the composite group is the product of the successive ramification indices, by the exact sequences projecting each composite value group onto its outermost value group with kernel the remaining residue valuation group.

The kernel of
\[
 \Gamma/2\Gamma\longrightarrow\Gamma_N/2\Gamma_N
\]
has dimension at most $\nu_2(e)$. If $g\in\Gamma$ becomes $2h$ in $\Gamma_N$, send its class to $h\bmod\Gamma$. The value group is torsion free, so this is a well-defined injection of the kernel into the two-torsion of $\Gamma_N/\Gamma$.

Call an index $i$ exceptional if the images of the values of $u_i,v_i$ become dependent in $\Gamma_N/2\Gamma_N$. Each such index contributes a nonzero kernel vector supported on its own pair of coordinates. By disjointness these vectors are independent. Thus at most $\nu_2(e)$ indices are exceptional.

For each remaining $i$, the three coefficient values of its quadric remain distinct modulo $2\Gamma_N$. If all of $a_i,b_i,a_ib_i$ were nonsquares in $E$, the minimum-value argument in Lemma~\ref{lem:point} over $N$ would contradict the point on this quadric. Choose $\gamma_i$ among the three which becomes a square in $E$. All these chosen classes together have rank at most $\nu_2(f)$ over $K'$, by Lemma~\ref{lem:kummer}. Their rank over $K$ is the same because $K'$ is purely transcendental. At each exceptional index choose an arbitrary one of the three classes. The rank can increase by at most one per such choice. It follows that
\[
 c_K(\mathbf a)\leq \nu_2(f)+\nu_2(e)=\nu_2([N:\widehat M]).
\]
This holds for every field factor, proving $2^{c_K(\mathbf a)}\mid [L:M]$.
\end{proof}

\begin{remark}
Keeping the value group and the last residue field separate in this proof is essential. A finite extension can merge coefficient values modulo two even when it introduces no square roots in the residue field. Conversely, several factors can acquire points from the same square root. The minimization in $c_K$ counts the actual rank of a simultaneous choice.
\end{remark}

\section{The degree of the map}\label{sec:map}

Return to the arithmetic family~\eqref{eq:family}. Fix $S,T\in I_m$ and put
\[
 U_0=T\setminus S,\qquad W_0=S\setminus T,\qquad a=|U_0|,\quad b=|W_0|.
\]
Take a finite extension $F/k$ such that $(H_S)_F\st(H_T)_F$. Use $J=S\cup T$ in the definition of $\sk_F$. We first split the target while retaining a lower bound on the rank required to split the source.

\begin{lemma}[Choosing the target square roots]\label{lem:target}
There is an extension $E/F$ obtained by adjoining one square root for each $j\in T$, chosen from $a_j,b_j,a_jb_j$, such that the target is birational over its base to $B^m_E\times\PP^{4m}$ and
\begin{equation}\label{eq:rank}
 c_E(\mathbf a_S)\ \geq\ a+b-\dim\sk_F .
\end{equation}
Here $\mathbf a_S$ denotes the list defining $H_S$ including the inactive padding.
\end{lemma}
\begin{proof}
Cancel the common labels in the multiset comparison of Theorem~\ref{thm:class}. Every active index $j\in U_0$ now matches an index in $W_0$ having the same plane over $F$. Hence there is $r_j\in\sk_F$ supported on $j$ and the matched index, with nonzero $j$-component. For an inactive $j\in U_0$ choose instead a nonzero kernel vector supported on $j$ alone.

For each $j\in U_0$ take a line $L_j\subset V_j$ avoiding the $j$-component of $r_j$. For $j\in S\cap T$ choose any line in $V_j$. Put $L_T=\bigoplus_{j\in T}L_j$ and $E=F(\sqrt{L_T})$, meaning that we take representatives in $k^\times$ and adjoin their square roots to $F$. Every target pair becomes inactive. Since the $r_j$ map to independent vectors under projection to $\bigoplus_{j\in U_0} V_j/L_j$, we have
\[
 \dim\big(\sk_F\cap(V_{W_0}+L_T)\big)\leq\dim\sk_F-a .
\]
By Lemma~\ref{lem:kummer} over $F$, the kernel of $V_J\to A_E$ is $\sk_F+L_T$. Its intersection with $V_{W_0}$ is the projection of $\sk_F\cap(V_{W_0}+L_T)$ onto $V_{W_0}$ along $L_T$, and has dimension at most $\dim\sk_F-a$.

Every choice of one nonzero class from each of the $b$ planes indexed by $W_0$ spans dimension $b$ in $V_{W_0}$. Its image in $A_E$ therefore has dimension at least $b-(\dim\sk_F-a)$. These classes are part of every choice for $\mathbf a_S$, which proves~\eqref{eq:rank}.
\end{proof}

\begin{proposition}[Generic fiber bound]\label{prop:generic}
Let $F/k$ have degree $n$ and let
\[
 f:(H_S)_F\times\PP^r\dom (H_T)_F\times\PP^s
\]
be dominant. Take the closure of the graph and let $G$ be its generic fiber over the target. Then
\[
 2^a\mid n,\qquad 2^{a+b}\mid n\,\ind G .
\]
In particular, if $r=s$ the second divisibility holds with $\deg f$ in place of $\ind G$.
\end{proposition}
\begin{proof}
The first assertion follows from Theorem~\ref{thm:joint}. Let $\sigma$ denote the base automorphism from Lemma~\ref{lem:recover}. On the graph closure the projection to the target base equals the projection to the source base followed by $\sigma$. This holds on the dense graph domain, hence everywhere by separatedness.

Let $M_0$ be the target function field. Take $E$ as in Lemma~\ref{lem:target}. By geometric integrality $M_0\otimes_F E$ is a field $M_1$. Over $E$ the target is birational over its base to $B^m\times\PP^{4m+s}$. Identify $M_1$ with a purely transcendental extension of $E(B^m)$, using $\sigma^{-1}$ on the target base to give the coordinates of the source base. A point of $G$ over any field extension of $M_1$ projects to a point on the source generic product of quadrics over that extension, by the graph identity just proved.

A point of $G$ of degree $q$ over $M_0$ gives after base change a finite algebra over $M_1$ of dimension $q$, a product of fields by separability. On each field factor the source generic product has a point. Theorem~\ref{thm:index} shows that $2^{c_E(\mathbf a_S)}$ divides the degree of every factor, hence divides $q$. Now
\[
 a+b\leq c_E(\mathbf a_S)+\dim\sk_F
 \leq \nu_2(q)+\nu_2(n).
\]
Take the greatest common divisor over the closed points of $G$. For equal dimensions $G$ is the spectrum of the source function field over the target function field, so its index equals the degree.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
It remains to attain all pairs~\eqref{eq:degree}. Let $e=\nu_2(n)$ and $\ell=\min\{b,e-a\}$. Adjoin $\sqrt{a_i}$ for $i\in U_0$ and for any $\ell$ indices in $W_0$. The resulting degree $2^{a+\ell}$ divides $n$ by Lemma~\ref{lem:kummer}. Enlarge this field to degree $n$ over $k$. Match common indices by the identity. Of the remaining source factors, use projection of degree two on the $b-\ell$ unselected indices of $W_0$ and birational maps to $B\times\PP^4$ on the rest. All remaining target factors are birational to $B\times\PP^4$. The product map has degree $2^{b-\ell}$, since on a suitable open each factor map is finite of the specified degree and ranks multiply under products over a field.

By~\eqref{eq:degree}, $2^{b-\ell}$ divides $d$. If $S\ne T$ there is at least one target factor outside the common labels, because $|S\cap T|<m$. Its $\PP^4$ coordinate admits a rational self-map of any positive degree $h$ by raising one affine coordinate to the $h$th power and fixing the others. Compose with $h=d/2^{b-\ell}$. With an extra $\PP^1$ on both sides the same device works also when $S=T$. Necessity follows from Proposition~\ref{prop:generic}.
\end{proof}

\begin{example}
Take $S=\{1,2,3\}$ and $T=\{3,4\}$. No odd-degree extension suffices for domination in this direction. The least possible map degrees over fields of degrees $2,4,8$ are $4,2,1$ respectively, where the field may be chosen. For the middle value, adjoining $\sqrt{a_4}$ and $\sqrt{a_1}$ leaves just the projection of the second source quadric. Figure~\ref{fig:trade} shows all possibilities for the two valuations.
\end{example}

\newpage
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=.68cm,>=Stealth]
\fill[teal!9] (.99,2) -- (2,1) -- (3,0) --(6.35,0)-- (6.35,3.6)--(.99,3.6)--cycle;
\draw[->] (-.2,0)--(6.8,0) node[right] {$\nu_2(n)$};
\draw[->] (0,-.2)--(0,4.1) node[above] {$\nu_2(d)$};
\foreach \x in {0,...,6}{\node[below] at (\x,-.05) {\small$\x$};}
\foreach \y in {1,2,3}{\node[left] at (-.04,\y) {\small$\y$};}
\draw[teal!70!black,thick] (1,3.6)--(1,2)--(3,0)--(6.35,0);
\foreach \x in {1,...,6}{\foreach \y in {0,...,3}{
 \ifnum\numexpr\x+\y\relax>2\relax\fill[teal!80!black] (\x,\y) circle (2.5pt);\fi}}
\end{tikzpicture}
\caption{Attainable degree pairs for $a=1$, $b=2$. Each point represents all pairs with those two valuations. The field can depend on the pair.}
\label{fig:trade}
\end{figure}

\section{From projective point tests to domination}\label{sec:transfer}

The preceding explicit family uses one quadric for each pair of square classes. A related construction tests points on arbitrary projective schemes. The valuation and high-order perturbations in this section adapt Barez's construction~\cite[\S\S4--5]{Barez}. Here the residue field is the ground field of the point test itself. Lemma~\ref{lem:recover} ensures that arbitrary dominant maps from the comparison variety must respect the base up to an automorphism.

\begin{theorem}\label{thm:transfer}
Let $K$ be any field of characteristic zero and $Z$ a projective scheme over $K$. There exist positive integers $\ell,d$ and a smooth projective geometrically integral variety $Y$ with a morphism to $B^\ell$ whose generic fiber is geometrically rational of dimension $d$, such that over every extension $F/K$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Z(F)\ne\varnothing$.
\item $Y_F$ is birational to $B^\ell_F\times\PP^d$ over $B^\ell_F$.
\item $Y_F$ is stably birational to $B^\ell_F$.
\item $B^\ell_F\st Y_F$.
\end{enumerate}
If $Z$ is presented by $h\geq1$ homogeneous quadratic equations in $n\geq1$ variables, $\ell,d$ can be chosen in terms of $h,n$ alone.
\end{theorem}

We use a standard projection argument. For the geometry of linear spaces and rationality on intersections of two quadrics, compare Ji and Suzuki~\cite{JS}.

\begin{lemma}\label{lem:plane}
A smooth geometrically integral complete intersection of $h$ quadrics of positive dimension containing a projective $(h-1)$-plane over its field of definition is rational over that field.
\end{lemma}
\begin{proof}
Use coordinates $(\lambda,y)$ with the given plane defined by $y=0$ and $\lambda$ of length $h$. The equations are
\[
 L(y)\lambda+Q(y)=0
\]
with $L$ a square matrix of linear forms. For fixed geometric $[\lambda]$, the map $y\mapsto L(y)\lambda$ has rank $h$ by smoothness on the plane. The incidence of $([y],[\lambda])$ satisfying $L(y)\lambda=0$ therefore has dimension at most $\dim\PP(y)-h+h-1$ when nonempty. Thus $L(y)$ is generically invertible. Solving for $\lambda$ gives a rational inverse to projection onto $[y]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
We can use quadratic equations $q_1,\ldots,q_h$ for $Z$ in $\PP^{n-1}$. Indeed take a Veronese embedding of degree at least the maximum degree of homogeneous ideal generators. Inside its image, multiplying each generator by all monomials of the complementary degree gives equivalent linear equations, as seen on the standard affine opens. The Veronese ideal is generated by quadratic exchanges of variables between pairs of monomials. To see this, group monomials with the same image. Two factorizations into monomials of the prescribed degree differ by a permutation of the variables among equally sized groups, hence by a sequence of pairwise exchanges. Finally a linear equation can be replaced by all its products with one coordinate. Add a zero equation if necessary.

Choose integers $r,\ell$ with
\[
 r>hn+h^2+2h,\qquad 2^{2\ell}\geq h+r,\qquad \ell\geq1.
\]
Use the ordered parameters $(t_1,\ldots,t_{2\ell})=(u_1,v_1,\ldots,u_\ell,v_\ell)$ at $o^\ell$. Select $h+r$ distinct squarefree monomials $b_1,\ldots,b_h,c_1,\ldots,c_r$ in the parameters, allowing $1$. With $X_1,\ldots,X_h$ blocks of length $n$ and $W$ a block of length $r$, impose over $K(B^\ell)$ the equations
\begin{equation}\label{eq:generic}
 \sum_{j=1}^h b_jq_i(X_j)+
 \sum_{\alpha=1}^r c_\alpha W_\alpha^2+
 t_1^3 M_i(X,W)=0,\qquad 1\leq i\leq h .
\end{equation}
Here each $M_i$ ranges over linear combinations of all quadratic monomials involving at least one $W$ variable. We will choose its coefficients in $K$.

\smallskip
\noindent\textit{Smoothness and integrality.}
Over the algebraic closure of the function field the ambient dimension is $N=hn+r-1$. Off $W=0$, the permitted perturbations prescribe arbitrary first jets since a nonvanishing $W_\alpha$ can multiply every linear form. Thus at each fixed point vanishing and rank loss of the Jacobian cost $h+(N-h+1)=N+1$ conditions on the coefficients. On $W=0$ the matrix of derivatives in the $W$ directions alone varies over all $h\times r$ matrices. Rank loss there costs $r-h+1>hn-1$ conditions. The codimension of the matrices of rank below $h$ among $h\times s$ matrices for $s\ge h$ is $s-h+1$, by parameterizing the rank $h-1$ stratum by its image hyperplane and the surjection onto it. Lower ranks have smaller dimension by the same calculation.

Both bad incidences therefore have images contained in proper closed subsets of the coefficient space. Since $K$ is infinite, tuples from $K$ are Zariski dense even over the algebraic closure of the function field. Choose coefficients in $K$ outside both closed subsets. By the projective dimension theorem the intersection is nonempty, and the rank calculation makes it smooth of dimension $d=N-h>0$. It is geometrically connected. Indeed the Koszul resolution of its structure sheaf has negative twists in positions $1$ through $h<N$. The cohomology of line bundles on projective space~\cite[Tag 01XS]{Stacks} gives only constants as global functions after extending to the algebraic closure. Smoothness and connectedness give geometric integrality.

\smallskip
\noindent\textit{Rationality from planes.}
Over the algebraic closure there is an $(h-1)$-plane in the subspace $X=0$ on the intersection. Having found $j<h$ independent common zeros mutually orthogonal for the polar forms on the $W$ space, impose on the next vector at most $hj$ linear orthogonality equations and $h$ quadratic equations. The solution space has dimension at least $r-hj-h>j$, so a vector exists outside the current span. Lemma~\ref{lem:plane} now gives geometric rationality.

If $z\in Z(F)$, the substitution $X_j=\lambda_j z$ and $W=0$ gives such a plane over $F(B^\ell)$ using any representative of $z$. Thus the intersection becomes rational over this field.

\smallskip
\noindent\textit{Recovery of a point.}
Suppose~\eqref{eq:generic} has a point over $F(B^\ell)$. Use the iterated valuation at $o^\ell$ with ordered group $\ZZ^{2\ell}$ and residue field $F$ as in Section~\ref{sec:index}. Compare the values
\[
 \nu(b_j)+2\min_k\nu(X_{jk}),\qquad
 \nu(c_\alpha)+2\nu(W_\alpha),
\]
discarding zero blocks and zero single entries. Their residues modulo two are pairwise distinct. Write $\mu$ for the smallest coordinate value of the entire vector. The least displayed value is at most $2\mu+(1,\ldots,1)$ and every perturbation term has value at least $2\mu+(3,0,\ldots,0)$ in lexicographic order. A unique minimum from a $W$ entry would therefore be impossible in any equation. For a minimizing block $j$, take $k$ of least coordinate value in that block. Divide every equation by $b_jX_{jk}^2$ and reduce. The same nonzero residue vector, with $k$th coordinate one, satisfies all the $q_i$.

\smallskip
\noindent\textit{Passage to the total space.}
Take the closure of the generic intersection in $B^\ell\times\PP^N$ and a projective resolution unchanged on the smooth open~\cite{BMT}. The smooth generic fiber is unchanged because the original morphism is smooth over a dense open in the base, by spreading out the smooth projective generic fiber. The result $Y$ is geometrically integral by geometric integrality of the base and generic fiber. The plane argument proves (i) implies (ii). The implications from (ii) to (iii) and from (iii) to (iv) are immediate.

Assume (iv). The dominant map $B^\ell_F\times\PP^q\dom Y_F$ composed with the base projection is the first projection followed by a base automorphism, by Lemma~\ref{lem:recover}. Precompose on the base with the inverse automorphism. On the generic fiber this gives a rational map from projective space over $F(B^\ell)$ to~\eqref{eq:generic}. Specializing on its open domain gives a point, which yields $Z(F)\ne\varnothing$ by the reduction just proved.
\end{proof}

\begin{example}[Finite unions of square conditions]
Let $e_1,\ldots,e_t\in K^\times$ and let $\mathcal U$ be any upward closed family of subsets of $\{1,\ldots,t\}$. For each minimal member $A$ take the finite field extension $K(\sqrt{e_i}:i\in A)$ in a fixed algebraic closure, and take the disjoint union of their spectra. This is a projective scheme, including the cases of an empty union or a component $\Spec K$. It has an $F$-point precisely when $\{i:e_i\in F^{\times2}\}\in\mathcal U$. Indeed an embedding of a component gives the roots. Conversely choose an embedding into an algebraic closure of $F$. If all the required roots occur in $F$, the embedding has image in $F$. Theorem~\ref{thm:transfer} realizes exactly this predicate by stable domination. The same finite conditions occur in the marked-point theorem of Barez~\cite[Theorem~2]{Ninefold}. More precisely take $K=\QQ$ and let the $e_i$ be the first $t$ entries of his independent sequence. Add the components $\Spec\QQ(\sqrt c)$ for $c=13,17,221$. His criterion, applied to a program listing the minimal members of $\mathcal U$, identifies the resulting predicate with $R$-equivalence of the corresponding two points on his fixed ninefold. Here $R$-equivalence means that the points can be joined by a chain of rational curves defined over the field. This comparison alone uses the external marked-point theorem.

The constructions of Sections~\ref{sec:single}--\ref{sec:map} exploit the additional symmetry of three specific square conditions to classify maps between the resulting varieties themselves.
\end{example}

\section{Scope and further questions}

The degree criterion concerns the existence of a field of a specified degree. It does not say that every field of that degree works. For a given field the multiset condition gives an exact test for domination. For the degree of a map over that fixed field, Theorem~\ref{thm:index} and Proposition~\ref{prop:generic} give obstructions. Determining all degrees for each fixed field would require controlling interactions between repeated or overlapping square-class planes.

The common base surfaces serve two purposes. Their two-forms force an arbitrary map to respect the base factors, and each factor supplies a separate pair of parameters for the generic index. It would be useful to know the smallest dimension in which arbitrary finite systems of the degree constraints in Theorem~\ref{thm:joint} can be realized together with the map degrees in Theorem~\ref{thm:main}.

\clearpage
\phantomsection

\end{document}